\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The lattice kissing constant in dimension 12 equals 756},
  pdfauthor={Thijs Laarhoven},
  pdfsubject={The maximum number of shortest vectors in a twelve-dimensional Euclidean lattice},
  pdfkeywords={Lattice kissing number, minimal vectors, Coxeter-Todd lattice, parity classes, spherical codes}
}
\newcommand{\R}{\mathbb R}

\newcommand{\lat}{\kappa_{\mathrm{lat}}}
\newcommand{\Min}{\operatorname{Min}}

\newcommand{\rank}{\operatorname{rank}}

\begin{document}
\title{The lattice kissing constant in dimension 12 equals 756}
\toctitle{The lattice kissing constant in dimension 12 equals 756}
\titlerunning{The lattice kissing constant in dimension 12 equals 756}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{14 December 2026}
\maketitle

\begin{abstract}
We prove that a twelve-dimensional Euclidean lattice has at most
756 shortest nonzero vectors. Equality holds precisely for the
Coxeter--Todd lattice up to similarity.

We group the vectors of twice the squared minimum into orthogonal
frames modulo twice the lattice. Relations among four shortest
vectors and two spherical moment inequalities force many large
frames. We count the ways in which four lines of such a frame
can lie in a copy of $D_4$. This gives a contradictory inequality
unless six orthogonal directions occur in the projection along
a copy of $D_6$. At equality, these lifts and a lift of their half-sum
determine the entire lattice.
\end{abstract}

\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclosure.} AI systems, primarily \mbox{OpenAI ChatGPT 6.3 Astra},
carried out most of the work reported in this paper. This included developing
the proofs, deriving the numerical bounds, writing and running the verification
code, and drafting the manuscript. The author has not yet independently
verified all parts of this work.
\end{minipage}\par

\section{Introduction}

How many balls can touch a given ball in a lattice packing of equal
balls in $\R^{12}$? For a Euclidean lattice $L$, write $\Min(L)$ for
the set of its shortest nonzero vectors. Each of these vectors gives
one contact when the packing is scaled to tangency. The lattice
kissing constant in dimension $n$ is
\[
            \lat(n)=\max_{\rank L=n} |\Min(L)|.
\]
Watson~\cite{Watson} determined these constants through dimension
nine. Martinet~\cite[Problem 2.1]{Martinet} asked how far the analysis
can be carried in the next few dimensions. In dimension twelve the
Coxeter--Todd lattice $K_{12}$ has 756 shortest vectors~\cite{CS,NS}.
We consider arbitrary real lattices and count both signs.

\begin{theorem}\label{th:main}
We have $\kappa_{\mathrm{lat}}(12)=756$. Every lattice attaining this
value is similar to $K_{12}$.
\end{theorem}

The proof uses some of the counting arguments for dimensions ten
and eleven~\cite{Ten,Eleven}. We give all details here. Neither
of those kissing bounds nor estimates for Hermite constants
are needed.

\subsection{Outline of the proof}

Normalize the squared minimum of $L$ to two. Let $m$ count
\emph{shortest lines}, meaning pairs $\{x,-x\}$ with $\|x\|^2=2$.
More generally we count any nonzero vector up to sign as a line
of its specified squared length. The following three steps prove
the upper bound and uniqueness.
\begin{enumerate}
\item For each parity class in $L/2L$, collect its lines of squared
length four into a \emph{frame}. Write $X_k$ for the number of frames
of size $k$. Section~\ref{sec:angle} shows that $m\ge378$ forces
\begin{equation}\label{eq:key}
 4X_4+10X_5 < 14X_6+\frac{46}{35}\sum_{k=7}^{12}\binom{k}{4}X_k .
\end{equation}
Two distinct pairs with the same signed sum give a relation between four lines.
The three ways of pairing them constrain three classes at once.
\item A copy of $E_7$ gives at most 375 lines by Section~\ref{sec:e78}.
Otherwise every choice of four lines from a frame of size at least six
gives a $D_4$ by taking pairwise half-sums and half-differences.
This $D_4$ has two other internal frames. Counting their extensions
in Sections~\ref{sec:inc} and~\ref{sec:inc6} gives the reverse of
\eqref{eq:key}, except for one configuration over a $D_6$.
\item In this configuration the projection off the $D_6$ contains
six orthogonal directions. Counting the remaining layers gives
$m\le378$, and their lifts are determined up to isometry.
\end{enumerate}

\subsection{The construction with 756 shortest vectors}

Here is a direct count in the hexacode construction of $K_{12}$.
Let $\omega=e^{2\pi i/3}$, $R=\mathbb Z[\omega]$, and identify
$R/2R$ with $\mathbb F_4$. In $R^6\subset\mathbb C^6$ take the inverse
image modulo two of the code with generator matrix
$[I_3\mid (\omega^{ij})_{0\le i,j\le2}]$.
To identify this model, index the last three coordinates by $0,1,2$.
Take twice their unit vectors in order $2,1,0$, their multiples by
$\omega$, then the three displayed rows lifted to $R$ and their
multiples by $\omega$. This is a $\mathbb Z$-basis, since subtracting
the lifts to clear the first three coordinates leaves precisely
$(2R)^3$ in the last three. Its real Gram matrix agrees with
the entry K12 in~\cite{NS}.

Every three columns are independent, since all square minors of
the Fourier block are nonzero. Its $2\times 2$ minors are nonzero
because the ratio of two rows takes three distinct values,
and the full determinant is Vandermonde. Thus the minimum nonzero weight is
at least four. Prescribing two zero positions gives a one-dimensional
subcode, so there are $3\binom62=45$ words of weight four.
Each nonzero residue has two unit representatives. Hence the
squared minimum is four before rescaling, with
$6\cdot6+45\cdot2^4=756$ vectors from the zero word and the
weight-four words.
As a check, after scaling to squared minimum two the resulting lattice
has $X_6=1701$ and all other $X_k$ with $k\ge1$ vanish. The optional
\texttt{anc/witness.py} verifies this by integer enumeration.
The script \texttt{anc/relations.py} reconstructs the $207\,900$
relations on four shortest lines in this example.

\subsection{Sections and layers}

Every root lattice considered below has squared minimum two.
We use $D_j=\{z\in\mathbb Z^j:\sum_i z_i\in2\mathbb Z\}$.
A sublattice $B$ is primitive if it is the full intersection of
$L$ with its span. In that case the orthogonal projection $P$ off
its span is a lattice, since a basis of $B$ extends to a basis of
$L$. Vectors with the same projection form a layer, with horizontal
parts in one coset of $B$. A tie in rounding a coordinate means
that it belongs to $\mathbb Z+1/2$. For $p\ne0$ the number of shortest lifts
of $p$ equals the number of shortest lines over the pair $\pm p$.

For a layer with a shortest lift the horizontal part must minimize
the norm in its coset. In a coset of $D_j$ we first round each
coordinate to the nearest integer. If the sum has the wrong parity,
changing a rounded coordinate with error $u$ to the next closest
integer costs $1-2u$ in squared distance. It suffices to do this at
a largest error, at zero cost in case of a tie. With $s>0$ ties
there are exactly $2^{s-1}$ nearest choices. With no ties there
is a unique nearest choice unless the parity is wrong. In that case
one may correct at any position of largest error, with two choices
of sign at each position if all errors are zero.

\section{An angular inequality for the parity classes}\label{sec:angle}
We first prove the strict inequality~\eqref{eq:key}, assuming only
that $m\ge378$. In particular, we make no assumption on the rank
of the sublattice generated by the shortest vectors.

Two vectors on different lines in the same parity class have
squared lengths summing to at least eight, by applying the minimum
to their half-sum and half-difference. Equality forces orthogonality.
Thus each frame has size at most twelve, the shortest lines occupy
$m$ distinct nonzero classes, and a class containing a line of
squared length below four contains no other line of squared length
at most four.

\subsection{Pairs of shortest lines}

Assign each unordered pair of distinct shortest lines to the parity
class of $x+y$, where $x,y$ represent the two lines. Its parameter
$t=|\langle x,y\rangle|/2$ lies in $[0,h]$ with $h=1/2$.
For $t>0$ orient the representatives to make $z=x+y$ the shorter
sum. Its squared length is $4-4t$. Hence all pairs in its class have
the same $t$, and we can fix the same $z$ up to sign. This class
contains a shortest line exactly when $t=h$. The differences
$x-y$ have squared length $4+4t$ and lie in $z^\perp$.

When $t=0$, the sum and difference give two distinct members
of the frame in that class. Conversely the half-sum and
half-difference of any two frame members give such a pair.
Thus the number of pairs assigned to a frame of size $k$ is
$\binom{k}{2}$.

\subsection{The three partitions of four lines}

Consider four distinct shortest lines admitting signed representatives
$x+y+z+w=0$. The signs are unique up to simultaneous reversal,
as any alternative gives a proper vanishing subsum. All six inner
products are nonpositive, since the three at each vector sum to
$-2$ and are at least $-1$. Opposite pairs have the same parameter
and parity class. The three partitions into two pairs have parameters
$t,u,v$ with $t+u+v=1$.

Two distinct pairs in one class with $t>0$ always give such a
partition. They have no line in common by parity, since shortest lines have distinct classes.
Their short sums agree up to sign. For the partition
$\{x,y\},\{z,w\}$ the two differences have squared lengths
$4(1+t)$ and $|\langle x-y,z-w\rangle|=4|u-v|$.
Their normalized absolute inner product is therefore $|u-v|/(1+t)$. In a class
with $t=0$, two pairs give a partition exactly when their two-element
subsets of the frame have one member in common. Indeed that member
is their common signed sum, and a shared frame member recovers
disjoint shortest pairs by taking half-sums and half-differences.
Each pair then has $2(k-2)$ partners.

\subsection{Two spherical moments}

Use the two polynomials
\[
 P(t)=\frac{224t^4-84t^2+3}{143},\qquad
 Q(t)=\frac{11t^2-1}{10},\qquad F(t)=1+\tfrac{17}{2}P(t).
\]
On unit vectors in dimensions twelve and eleven, respectively,
$P$ and $Q$ give nonnegative sums over ordered pairs of inner
products, including the diagonal. These are normalized Gegenbauer
polynomials. For a direct check, $Q$ comes from the Gram matrix
of $xx^{\mathsf T}-I/11$. For $P$ take $x^{\otimes4}$, subtract
$1/16$ times the sum over the six placements of
$x\otimes x\otimes I$, and add $1/(16\cdot14)$ times the sum over
the three pairings of $I\otimes I$. The tensor has zero trace in
any two slots. Its inner product with the corresponding tensor
for $y$ therefore equals its contraction with $y^{\otimes4}$,
giving $143P(\langle x,y\rangle)/224$.

Put $p=16.9$, $c=17.85$, $\lambda=0.322$ and
\[
 \delta_2=\delta_3=0,\quad \delta_4=4,\quad\delta_5=10,\quad
 \delta_6=-14,\qquad \delta_k=-\tfrac{46}{35}\tbinom{k}{4}
 \quad(7\le k\le12).
\]
All decimals are exact. We use functions $Z,b$ on $[0,h]$, with
$b\ge0$, $b(0)=0$, and define
\[
 W(t,u,v)=Z(t)-b(t)Q\left(\frac{u-v}{1+t}\right).
\]
The certificate below proves the following inequalities.
\begin{align}
 \sum_{\rm cyc} W(t,u,v)&\ge0
 &&(0\le t,u,v\le h,\ t+u+v=1),\label{eq:cyc}\\
 \binom{k}{2}\big(F(0)+2(k-2)Z(0)\big)+\lambda\delta_k&\le p
 &&(2\le k\le12),\label{eq:at0}\\
 r\big(F(t)+b(t)+(r-1)Z(t)\big)&\le
 \begin{cases}p& t<h,\\ c& t=h\end{cases}
 &&(0<t\le h,\ r\ge1).\label{eq:atr}
\end{align}

\subsection{Summing over the parity classes}

We argue by contradiction. Suppose $m\ge378$ and
$\sum_{k=2}^{12}\delta_k X_k\ge0$. Start with the sum of $F(t)$
over all unordered pairs of shortest lines. For each relation, counted once up to
permutation and overall sign, add twice $W$ per partition with
its own parameter first.
Also add $\lambda\delta_k$ per frame of size $k\ge2$.
These additions together are nonnegative by \eqref{eq:cyc}.

A frame contributes at most $p$ by \eqref{eq:at0}, since each
pair occurs in $2(k-2)$ partitions and a partition uses two pairs. For $r$ pairs
in a class with $t>0$, the terms involving $-b(t)Q$ sum to at most
$rb(t)$ by positivity on the $r$ normalized differences in dimension
eleven. Indeed each unordered pair of these directions occurs twice
and the diagonal contributes $r$ to the sum of $Q$. The $Z$ terms
contribute $r(r-1)Z(t)$, so \eqref{eq:atr} bounds the entire class.
No pair lands in the zero class. There are at most $4095-m$
available classes outside the shortest ones. On the other hand, on
one unit representative $x/\sqrt2$ per shortest line the ordered
sum of $F$ including the diagonal is at least $m^2$ by positivity
for $P$. As $F$ is even, we obtain
\[
   \frac{m^2-m F(1)}{2}\le (4095-m)p+mc .
\]
After moving the right side to the left and doubling, this reads
$m^2-11.4m-8190p\le0$. But at $m=378$ the left side is
$819/5>0$, and it increases thereafter. This proves \eqref{eq:key}.

\subsection{A rational certificate for the weights}

At the endpoints take
\[
 (Z(0),b(0))=(0.0307,0),\qquad
 (Z(h),b(h))=(-0.012,0.1484).
\]
For $0<t<h$ let $Z(t)=Z_*(t)$ and $b(t)=(1+t)^2 B(t)$.
With $x=4t-1$ the coefficients in the basis
$1,x,(3x^2-1)/2,(5x^3-3x)/2$ are
\[
\begin{array}{c|rrrr}
10^5Z_*&-6040&6620&-2895&1028\\
10^5 B&68200&-78530&34630&-17310 .
\end{array}
\]
Substitution in \eqref{eq:at0} gives slack at least $879/17875$.
For \eqref{eq:atr} the quadratic in $r$ is bounded above by its
maximum over the reals. At $t=h$ one checks
$-4cZ(h)>(F(h)+b(h)-Z(h))^2$. In the interior it suffices to
verify $Z_*<0$ and
\[
  D(t)=-4pZ_*(t)-\big(F(t)+(1+t)^2 B(t)-Z_*(t)\big)^2>0 .
\]

For \eqref{eq:cyc} use the interior polynomial
\[
 W_*(t,u,v)=Z_*(t)+B(t)\big((1+t)^2-11(u-v)^2\big)/10,
 \qquad C(t,u,v)=\sum_{\rm cyc} W_*(t,u,v).
\]
The symmetric polynomial $C$ has degree at most five. With the
first two elementary symmetric functions fixed, it is affine in
the third, $tuv$. Extrema of $tuv$ on such a slice occur at the
boundary or with two arguments equal. Indeed at three distinct
interior arguments the Jacobian of the elementary symmetric functions
is nonsingular. Thus two one-variable tests suffice on the closed
triangle for the interior formula. For a genuine endpoint $h$ use
\[
 E(t)=W_*(t,h-t,h)+W_*(h-t,t,h)+W(h,t,h-t).
\]
At the vertex $(0,h,h)$ one has $Z(0)+2Z(h)-2b(h)/45>0$.

For completeness the table gives lower bounds on all Bernstein
coefficients on each half of the stated interval, at the indicated
degree. For an interval half $[a,a+w]$, write the polynomial at
$a+wx$ as $\sum_{i=0}^n q_i x^i$. The coefficient of index $j$ is
$\sum_{i=0}^j q_i\binom ji/\binom ni$. This gives the table by
rational arithmetic and certifies positivity throughout, since the
Bernstein basis is nonnegative and sums to one.
\begin{center}
\begin{tabular}{lccc}
\hline
Polynomial & Interval & $n$ & Lower bound\\
\hline
$B$ & $[0,h]$ &3& $0.0699$\\
$-Z_*$ & $[0,h]$ &3& $0.01287$\\
$D$ & $[0,h]$ &10& $0.00067$\\
$C(t,t,1-2t)$ & $[1/4,h]$ &5& $0.000056$\\
$C(t,h-t,h)$ & $[0,h]$ &5& $0.000056$\\
$E$ & $[0,h]$ &5& $0.000038$\\
\hline
\end{tabular}
\end{center}
The accompanying \texttt{anc/verify.py} reproduces these tests over
the rationals.

\section{Sections of types \texorpdfstring{$E_8$ and $E_7$}{E8 and E7}}\label{sec:e78}
We prove that $m\le360$ in the presence of $E_8$, and $m\le375$
in the presence of $E_7$ without $E_8$. Write $B$ for the given
root lattice and $P$ for the projection perpendicular to its span.
In both cases $B$ is primitive, as will follow from its covering
radius. For $p\in P$ write $h_p=\|p\|^2$. The horizontal parts of
the lifts of $p$ form a coset of $B$ that depends additively on $p$.
We count shortest lifts over one sign of each nonzero pair $\pm p$.

\subsection{The case of \texorpdfstring{$E_8$}{E8}}

Take $B=D_8\cup((1/2,\ldots,1/2)+D_8)$, with $120$ shortest lines
by counting roots in the two cosets. If $u_i$ are the distances of
the coordinates of a point to the integers and $M=\max_i u_i$,
rounding and correcting parity on a position of maximum error gives
squared distance to $D_8$ at most
\[
 \sum_i u_i^2+1-2M\le1+M\Big(\sum_i u_i-2\Big).
\]
Either $\sum_i u_i\le2$, or the same holds for the half-integer grid
with errors $1/2-u_i$. Thus $B$ has covering radius at most one.
An extra coset in its span would violate the minimum, and every
nonzero projection satisfies $h_p\ge1$.

The horizontal parts of shortest lifts over $p\ne0$ have squared
norm $2-h_p\le1$ and pairwise nonpositive inner products. There are
at most $16$ such lifts. Indeed a zero part is alone, and for $N$
nonzero parts normalized to unit length with Gram entries $t_{ij}$,
\[
 N^2/8\le\sum_{i,j}(t_{ij}^2+t_{ij})\le2N
\]
by the rank bound and the nonnegativity of the squared norm of the
sum. Distinct projected pairs of squared norm at most two in one
class of $P/2P$ have both half-sums and half-differences of squared
norm at least one. Hence both projections have squared norm two and
are orthogonal. Such a class contributes at most four lines, as the
horizontal part is zero. The zero class gives no nonzero projection
of squared norm at most two. This yields $m\le120+15\cdot16=360$.

\subsection{Distances for \texorpdfstring{$E_7$}{E7}}

Assume now that $E_8$ is absent and take
\[
 B=(D_6\oplus\sqrt2\mathbb Z)+\mathbb Z(s,1/\sqrt2),
 \qquad s=(1/2,\ldots,1/2)\in\mathbb R^6,\qquad
 \rho=(e_1,1/\sqrt2).
\]
The two cosets give $30+1+32=63$ shortest lines. The lattice is
even of Gram determinant two, $\rho\in B^*$ and $2\rho\in B$.
For $z=(x,\sqrt2 t)$ let $D,D'$ denote the squared distances to
$B,\rho+B$, respectively. We may take $0\le t\le1/2$ by translation
and reflection. Let $u_i$ be the six distances of $x_i$ to the integers,
$U=\sum_i u_i$, $M=\max_i u_i$, $N=1/2-\min_i u_i$, and $T=1/2-t$.
Rounding on the two grids gives
\[
 D\le\min\{1+M(U-2)+2t^2,\ 1+N(1-U)+2T^2\}.
\]
We may interchange the grids by subtracting $(s,1/\sqrt2)$ and
reflecting the last coordinate. These operations preserve both
distances. Taking $U\ge3/2$, the second bound
gives $D\le3/2$, with equality only if $t=0$ and $x-s$ is an odd-sum
integer tuple in the reduced coordinates. Indeed $N$ must vanish.
Hence $B$ is primitive and $h_p\ge1/2$ for $p\ne0$.
Equality would give $E_8$. After the above changes of coordinates
and a translation by $B$, the lift has horizontal part $(x,0)$ with
$x-s$ odd-sum integral. Rotate or reflect the last two axes,
along the seventh coordinate and $p$, so that $(\sqrt2,0),(0,1/\sqrt2)$
become $(1,1),(1/2,-1/2)$. The extra lift minus the spinor generator
is then $(x-s,0,-1)$, generating $D_8$ with $D_6$ and $(0,1,1)$.
The spinor generator completes $E_8$. Thus $h_p>1/2$.

For $1<D<3/2$ we claim that $D+D'<3/2$. Round both cosets to the
integer grid, where their required parities differ, and then do the
same on the half-integer grid. Using $2t^2+2T^2=1/2-4tT$ gives
\[
 D+D'\le 3/2+2\min\{M(U-1),N(2-U)\}-4tT.
\]
With $U\ge3/2$, if $U\ge2$ the inequality is strict unless
$tT=0$ and either $N=0$ or $U=2$. In those cases the two rounding
bounds give $D\le1$ or, for $N=0$ and $t=0$, direct inspection gives
$D\in\{1/2,3/2\}$. If $U<2$, then
$M(2-U)<2t^2$ and $N(U-1)<2T^2$ since $D>1$.
Multiplying gives $M(U-1)N(2-U)<4t^2T^2$, so the smaller
of the two terms in the minimum is strictly below $2tT$. When $D=3/2$, the equality description
above gives $D'=0$.

For $h_p<1$ and $p\ne0$ we have $D\ge2-h_p>1$ for any horizontal
representative. Thus $p$ lifts with horizontal part $\rho+v$ where
$\|v\|^2<h_p-1/2$. For distinct nonzero pairs $\pm p,\pm q$ of this
kind use the two residuals $v,w$ to lift $p\pm q$ with $v\pm w$.
Averaging gives
\[
 2\le h_p+h_q+\|v\|^2+\|w\|^2<2(h_p+h_q)-1.
\]
Consequently $h_p+h_q>3/2$ for distinct nonzero pairs, also when one
squared norm is at least one. In one class modulo $2P$ we even have
$h_p+h_q>3$, by applying the first bound to $(p\pm q)/2$.

\subsection{Layers with twelve lifts}

On $B/2B$ put $Q(b)=\|b\|^2/2\bmod 2$. Its polar form is the
ordinary pairing modulo two, with radical of dimension one by the
Gram determinant. The radical is generated by $\delta=2\rho\bmod 2B$,
with $Q(\delta)=1$. Translation by $\delta$ interchanges the values
of $Q$. The $63$ root lines give distinct classes of value one by the
half-sum argument. The roots are transitive under root reflections.
Indeed roots with pairing one are interchanged by reflection in their
difference, signs can be changed, each $D_6$ root pairs to one with
some spinor root, and a spinor root pairs to $\pm1$ with
$\alpha=(0,\sqrt2)$. Thus no root class is radical, and $\delta$
is the only remaining class of value one.

Every nonzero class of value zero is therefore $\delta+r$ for a root
$r$. The root symmetries
preserve $\rho+B$, the unique nonzero class in $B^*/B$.
Up to such a symmetry the class is $\delta+\alpha$, represented by
$2(e_1,0)$. Its representatives of squared norm four are precisely
$\pm2(e_i,0)$, as follows by inspecting $(e_1,0)+B$.
For $p\ne0$ the horizontal parts of shortest lifts have squared radius
$2-h_p<3/2$. By evenness their pairwise squared distances are two or
four. If all are two they form a simplex of size at most eight.
Otherwise choose a pair at squared distance four and apply the preceding
symmetry to its difference. Replacing the pair by each of the six
pairs about the same midpoint with differences $2(e_i,0)$ preserves
membership in the layer and the sum of squared lengths. All are
therefore shortest, with midpoint perpendicular to the six axes
in the horizontal space. The horizontal coset is
$(e_1,0)+\lambda\alpha+B$ with $1+2\lambda^2=2-h_p<3/2$.
The spinor part has squared distance at least
$3/2+2(1/2-|\lambda|)^2>1+2\lambda^2$, so there are exactly
twelve lifts. Equivalently, before applying the symmetry this coset
is $\rho+u r+B$ for a signed root $r$ and $u=1/2-|\lambda|\in(0,1/2]$.
Call the projection class \emph{large} in this case.
Since $h_p\le1$ and $h_p+h_q>3$ within a class, it contributes
exactly twelve lines.

\subsection{The other projection classes}

We prove that every other nonzero class contributes at most eight lines.
Only classes with several projected pairs supporting shortest lifts
need attention. All their squared norms exceed one and all but
possibly one exceed $3/2$ by the strict sum bound, so all but
possibly one layer are singletons. Give each shortest lift $l$
a label $b_l\in B/2B$ by writing $l=l_0+2w+b_l$ with $w\in L$
and a fixed lift $l_0$ in this projected class, taking one orientation
per projected pair. This is well-defined by primitivity. All labels
are distinct by parity in $L$. Within a layer their differences have
$Q=1$ since all squared distances are two.

Across layers labels cannot differ by a root class. The shorter
signed sum of the lifts would have squared norm at most four and
agree modulo $2L$ with a root while having nonzero projection.
This is impossible since two different lines in one parity class
have squared lengths summing to at least eight. With at least three
layers, a difference $\delta$ is impossible too, since the differences
to a third layer would have opposite values of $Q$ and neither
could be $\delta$.

With just two layers only a simplex of eight lifts and a singleton
could exceed the bound. Write $x_i$ for the eight horizontal parts.
Their pairwise squared distances are two, and they have equal
norm in dimension seven. Their centroid is zero, since it is
orthogonal to all seven independent differences $x_i-x_8$.
Thus $\langle x_i,x_j\rangle=\delta_{ij}-1/8$.
These seven differences generate $C\subseteq B$ with Gram matrix
$I+J$, where $J$ is the all-ones matrix. Its determinant is eight,
so $[B:C]=2$ and $2B\subseteq C$. Since $x_i\in C^*$, we have
$2x_i\in B^*$. Its squared norm is $7/2$, so $2x_i\notin B$.
For any $j\ne i$ take
\[
 z=-x_i-x_j=-2x_i+(x_i-x_j)\in\rho+B.
\]
We have $\|z\|^2=3/2$ and $z\cdot x_i=-3/4$.
If the lift $l_i$ and the singleton $l'$ differed in label by
$\delta$, both $(l_i\pm l')/2+(z,0)$ would lie in $L$, with
nonzero projections. Their mean squared norm would be
$1+3/2+z\cdot x_i=7/4$, a contradiction.

We can discard two-layer cases already bounded by eight.
In all remaining cases the differences across layers have $Q=0$.
Translate by a singleton label to make it zero. Now all labels have $Q=0$ and
remain distinct in the six-dimensional symplectic quotient by the
radical. The singleton labels are mutually orthogonal in this
quotient, so there are at most eight if all layers are singletons.
Otherwise the $k\ge2$ labels of the nonsingleton layer have polar
Gram matrix with zeros on the diagonal and ones elsewhere, of rank
$2\lfloor k/2\rfloor$. Their span contains a nondegenerate subspace
of this dimension. The singleton labels span a totally isotropic
space in its orthogonal complement. Thus $k\le7$ and the number
of labels is at most $k+2^{3-\lfloor k/2\rfloor}\le8$.

\subsection{When at least seventeen classes are large}

The zero class contributes only the $63$ horizontal lines, since every
nonzero vector in $2P$ has squared length greater than two.
For at most sixteen large classes the bound is
$63+16\cdot12+15\cdot8=375$. Hence suppose the set $S$ of large
classes has size at least seventeen. Every class in the group $P/2P$
of order $32$ is a sum of two elements of $S$ by intersection with a
translate. In particular every large class belongs to a triple of
distinct large classes summing to zero.

For the three representatives $p,q,r$ of these layers, one of the
four signed half-sums $(p\pm q\pm r)/2\in P$ must vanish. Otherwise
they are four distinct pairs up to sign, since their classes before
taking half-sums are nonzero and distinct. Their squared norms sum
to $h_p+h_q+h_r\le3$, contradicting the strict pair bound $>3/2$.
After sign choices $p+q+r=0$. Writing their horizontal cosets as
$\rho+u_i r_i+B$ gives $\sum_i u_i r_i\in\rho+B$. Independently
choose $X_i\in\{0,1\}$ with mean $u_i$. The minimum squared norm
of $\rho+B$ is $3/2$ by inspection. Therefore
\[
 3/2\le\mathbb E\left\|\sum_{i=1}^3(u_i-X_i)r_i\right\|^2
       =2\sum_{i=1}^3u_i(1-u_i)\le3/2 .
\]
Every $u_i=1/2$. Thus each large layer has unit projection and
horizontal coset of order two, whose double in $B/2B$ has value zero. Indeed the horizontal
parts have squared norm one.

If some nonzero $p$ had $h_p<1$, its class would be nonzero since
the squared minimum of $P$ exceeds $1/2$. Write its class as a sum
of two large classes with unit representatives $q,r$. The same
half-sum argument forces $p=\pm q\pm r$. Its horizontal coset
therefore has order dividing two and its double in $B/2B$ is not
$\delta$, since adding $\delta$ interchanges the two values of $Q$.
Such cosets all have squared distance at most one, a contradiction.
Hence $P$ has minimum one.

Now for every nonzero $p$ with $h_p<2$ the same conclusion
$p=\pm q\pm r$ holds, since the four squared norms sum to less
than four. As before, the double cannot be $\delta$.
Restrict now to projections admitting shortest lifts.
If the doubled coset represents a nonzero class with $Q=0$,
there are twelve lifts at squared height one. A root class gives two
lifts at squared height $3/2$. The zero double requires squared
height two for a shortest lift. As for $E_8$, a class with several
projected pairs of squared norm at most two consists of orthogonal
pairs at squared height two. Thus each nonzero class that is not large contributes
at most five lines.

Finally $P$ has at most twenty unit pairs. For $N$ representatives
$v_i$ with Gram entries $t_{ij}$, the rank bounds for $v_i$ and for
$v_iv_i^{\mathsf T}-I/5$ in dimensions five and fourteen give
\[
 \sum t_{ij}^2\ge N^2/5,\qquad
 \sum(t_{ij}^2-1/5)^2\ge(4N/5)^2/14.
\]
Thus $N^2/28\le\sum t_{ij}^2(t_{ij}^2-1/4)\le3N/4$ since
$|t_{ij}|\le1/2$ off the diagonal. Equality at $N=21$ would force
every off-diagonal entry to be zero or $\pm1/2$ and every row to
have squared norm $21/5$ by equality in the first rank bound.
This is impossible since the squared row norms would be multiples
of $1/4$. In the case $|S|\ge17$ we conclude
$m\le63+20\cdot12+11\cdot5=358$.

\section{An incidence inequality for parity classes}\label{sec:inc}

From now on $E_7$ is absent. A \emph{full frame} is the set of
all lines of squared length four in a class of $L/2L$. In a
sublattice we also consider its \emph{internal frames}, defined
using its own parity classes. The $k$ lines of a full frame $F$
have representatives $2e_i$ on orthonormal axes. For $k\ge2$,
their pairwise half-sums and half-differences $e_i\pm e_j$ lie
in $L$ and generate $D_k$ on these axes.

Each choice of four lines in $F$ therefore gives a $D_4$.
Its lines of squared length four form three internal frames,
the four coordinate lines and the two sign parities of $(\pm1)^4$.
For any of these three frames write $r$ for the size of its full
frame in $L$ minus four. Let $r'_I,r''_I$ refer to the two
noncoordinate frames on the four axes $I$. Put
\[
             \mathcal E(F)=\sum_{\substack{I\subseteq F\\ |I|=4}}
                                 (r'_I+r''_I).
\]
Thus an extra line is counted once for each four-space on which
it occurs. We will need the following implication.

\begin{proposition}\label{prop:inc}
Suppose $L$ has rank twelve, squared minimum two, $m\ge378$, and
no copy of $E_7$ at this minimum. Suppose that $\mathcal E(F)\le46$ for each
full frame of size six.
Then, writing $H=\sum_{k=7}^{12}\binom{k}{4}X_k$, we have
\[
              4X_4+10X_5\ge14X_6+\frac{46}{35}H .
\]
\end{proposition}
Section~\ref{sec:inc6} will treat the hypothesis on frames of
size six. Here we first bound the corresponding sum on any
seven frame axes. The rank of the projection is then only five,
which will give a restriction on the pairs with five ties.

\subsection{Checkerboard sections}

For $j=4,6,7$ every copy of $D_j$ at this minimum equals the intersection of its span
with $L$. Indeed if $u_i$ are the distances of the coordinates
of a point to the integers and $M=\max_i u_i$, rounding and
correcting the parity at a maximal position gives squared distance
to $D_j$ at most
\[
        1+\sum_i u_i^2-2M\le 1+jM^2-2M\le j/4<2.
\]
In particular $2L\cap D_j=2D_j$, so the internal classes stay
distinct in $L/2L$. For $d,d'\in D_j$, equality modulo $2D_j$
means equality of the masks of odd entries and of the coordinate
sums modulo four. This follows by testing $(d-d')/2\in D_j$.

A shortest vector with half-integer entries on six axes
of a $D_6$ or $D_7$ is impossible. Indeed its remaining component has squared
length $1/2$. Together with $D_6$ on those six axes it generates
$E_7$. To see this in the usual model of $E_8$, change signs to
make the six entries positive and take the last component to be
$(1/2,1/2)$. The resulting lattice is $E_8\cap(e_7-e_8)^\perp$,
as doubling the half-vector gives the missing generator
$e_7+e_8$ modulo $D_6$.

\subsection{Projection along a \texorpdfstring{$D_7$}{D7}}

Fix seven frame axes and their $D_7$, let $P$ be the rank-five lattice obtained by
orthogonal projection off it, and put $G=P/2P$. Write
$h_p=\|p\|^2$. The horizontal parts of the lifts of $p$ form one
coset of $D_7$. We count nonzero pairs $\pm p$ admitting a shortest
lift. Call a pair of type $s$ if a shortest lift has exactly $s$
half-integer horizontal coordinates, where $s=4,5$. Such coordinates
are $\pm1/2$ and all remaining horizontal entries have absolute value
strictly below $1/2$, since the parity can be adjusted at a tie.
Write $a$ and $N$ for the numbers of pairs of types four and five.

Each pair of either type is alone among pairs with shortest lifts
in its class in $G$. Its class is nonzero, since $h_p\le1$ and
the squared minimum of $P$ is at least $1/4$ by rounding, with
equality excluded by the six-coordinate observation above.
Suppose $x,y$ are shortest lifts over different pairs in the same
class, with $x$ of one of the indicated types. Then $x+y$ is
congruent modulo $2L$ to a vector $d\in D_7$, by subtracting twice
a lift of the half-sum of the projections. The set of odd positions
of $d$ has even size. By flipping any even number of the tied
positions of $x$ we can toggle the corresponding bits of this set.
This replaces $x$ by another shortest lift over the same projection,
and we use the new class of $x+y$ for the comparison.
There are at most three positions outside the ties. If at most two
outside bits are set, arrange a set of size two. Such a class
contains a horizontal root, since the signs on the two positions
can be chosen to match the coordinate sum of $d$ modulo four.
This is impossible, as one of $x\pm y$ has squared length at most
four and neither is horizontal. If three outside bits are set,
arrange a set of size four meeting the ties. Its class contains
four horizontal lines of squared length four, from the sign choices
on that support with the prescribed sum modulo four. They span
the support by orthogonality. Now both $x\pm y$ must have squared
length four and be orthogonal to the support, contradicting the
tied entry of $x$ there. Thus $a+N\le31$.

\subsection{A graph on the seven axes}

For each pair of type five, mark the two positions outside the ties.
No two of these pairs have the same marked positions. Otherwise
orient the lifts so the five tied coordinates agree modulo $D_5$,
possible since negation interchanges the two sign parities.
Let $u,v$ be their remaining components, each of squared length
$3/4$. The difference on the five axes is even-sum integral,
the sum odd-sum integral. Hence
$\|u-v\|^2\ge2$ and $\|u+v\|^2\ge1$. Both are equalities.
Subtracting an element of $D_5$ from the sum of the lifts gives
$e_1+(u+v)$, with $e_1$ on the five common axes. Thus the unit
vector $u+v$ gives a sixth axis of a $D_6$. Since $\langle u,u+v\rangle=1/2$, the first lift now
gives the excluded $E_7$.

Suppose we can choose eight pairs of type five. Regard their distinct
marked pairs as the edges of a graph on seven vertices. For each
edge $e$ write $(x,p)$ for its chosen shortest lift, and put
$r_e=4\sum_{j\in e}x_j^2<2$. The Gram matrix $A$ of the eight
vectors $2p$ has diagonal entries $3-r_e$ and rank at most five.

\paragraph{Incident edges.}
First consider two incident edges $e=\{i,j\}, f=\{i,k\}$,
with lifts $(x,p),(y,q)$. Separate out position $i$, leaving
$D_6$ on the other six axes. On those axes write the two horizontal
parts as $s+a,t+b$, where $s,t$ have all entries $\pm1/2$ and
$a,b$ are supported at $j,k$, respectively. Choose the signs
so that $d=|a_j|=1/2-|x_j|$ and $d'=|b_k|=1/2-|y_k|$.
The remaining parts $u=(x_i,p),v=(y_i,q)$ satisfy
\[
             \|u\|^2=1/2+d-d^2,\qquad
             \|v\|^2=1/2+d'-(d')^2.
\]
There are two classes of signed half-tuples modulo $D_6$, distinguished
by the parity of the number of minus signs.
If $s,t$ have the same class, both $s\pm t$ belong to $D_6$.
Subtracting $s\pm t$ from the corresponding signed sums of the
lifts leaves lattice vectors with nonzero projections. The
corrections $a,b$ have disjoint support, so averaging gives
$2\le1+d+d'\le2$. Thus $x_j=y_k=0$.
In particular, at a vertex $i$ of degree at least three, two
incident edges have the same class. Once $x_j=0$ for one of them
we can switch both $s_j$ and $a_j$ to their negatives, keeping
the lift fixed while changing its half-tuple class. Comparing with
all remaining incident edges gives
\[
           \deg i\ge3,\quad \{i,j\}\text{ an edge}
           \quad\Longrightarrow\quad x_j=0
           \text{ in its lift}.
\]

For any two incident edges we can therefore take $s,t$ in opposite
classes, switching a sign if they were equal modulo $D_6$.
Both $s\pm t$ are now odd-sum integral. Correcting at a largest
entry of $a\pm b$ gives
\[
  2\le\|u\pm v\|^2+1+d^2+(d')^2-2\max(d,d').
\]
The right sides average to $2-|d-d'|$, forcing $d=d'$ and
$u\perp v$, since both right sides must equal two.
Writing $d_i$ for the degree of vertex $i$, we may
therefore define
\[
 \alpha_i=4x_j^2\quad\text{on any incident edge }e=\{i,j\}
 \text{ with lift }(x,p).
\]
Set $\alpha_i=0$ at isolated vertices. We have $0\le\alpha_i<1$,
with $\alpha_i=0$ for $d_i\ge3$. Thus
\[
 r_{\{i,j\}}=\alpha_i+\alpha_j,\qquad
 A_{\{i,j\},\{i,k\}}^2=16x_i^2 y_i^2=\alpha_j\alpha_k .
\]

\paragraph{Disjoint edges.}
For disjoint edges $e,f$ write $b_1\ge b_2\ge b_3\ge b_4$ for
the four absolute marked entries of their lifts. In both signed sums
the horizontal rounding errors are $1/2-b_j$ on these four positions
and zero elsewhere. Correcting parity costs at most $2b_4$.
Adding the squared projected lengths gives
\[
 2\le 5/2-T\pm 2\langle p,q\rangle,\qquad
 T=b_1+b_2+b_3-b_4 .
\]
Using both signs gives $0\le T\le1/2$ and $|A_{ef}|\le1-2T$.
Since $b_3^2+b_4^2\le2b_1b_2$, we have
$T^2\ge(b_1+b_2)^2\ge\sum b_j^2$. Consequently
\[
 A_{ef}^2\le(1-2T)^2\le1-4T^2\le1-r_e-r_f .
\]

\subsection{The rank bound}

Write $C=\sum_i\binom{d_i}{2}$ for the number of incident
edge pairs and $R=\sum_e r_e=\sum_i d_i\alpha_i$. The trace
is $24-R$. There are $28-C$ disjoint edge pairs, with $9-d_i-d_j$
edges disjoint from $\{i,j\}$. Write $\mathcal N(i)$ for the
neighbors of $i$ and $S=\sum_i\sum_{\{j,k\}\subseteq\mathcal N(i)}
\alpha_j\alpha_k$. Each unordered off-diagonal pair contributes
twice. Thus
\[
 \operatorname{tr}(A^2)\le
 \sum_e(3-r_e)^2+2S+2(28-C)
       -2\sum_{e=\{i,j\}}r_e(9-d_i-d_j).
\]
Since $\rank A\le5$, this gives
\begin{align*}
 0&\ge(\operatorname{tr} A)^2-5\operatorname{tr}(A^2)\\
 &\ge 10C-64+R^2+
 \sum_{e=\{i,j\}} r_e\bigl(72-10d_i-10d_j-5r_e\bigr)
 -10S .
\end{align*}
Use $2\alpha_j\alpha_k\le\alpha_j+\alpha_k$ and $r_e^2\le2r_e$,
improving to $r_e^2\le r_e$ whenever one endpoint has degree
at least three. In the bound for $-10S$ each neighbor $j$ of $i$
contributes $-5(d_j-1)$ to the coefficient of $\alpha_i$.
Collecting terms yields
\[
 0\ge 10C-64+R^2+
 \sum_{i:\,1\le d_i\le2}\alpha_i
 \sum_{j\in\mathcal N(i)}
 \bigl(67-10d_i-15d_j+5\mathbf{1}_{d_j\ge3}\bigr).
\]
Each possibility for the maximum degree leads to a contradiction.
\begin{enumerate}
\item If all degrees are at most four, the parenthesis is at
least $-8$. Also $C\ge11$ by distributing the degree sum $16$
as evenly as possible. Hence the right side is at least
$46+R^2-8R>0$.
\item For maximum degree five or six, at a vertex of degree two
the two neighbors have degree sum at most nine since their incident
edge sets overlap in at most one edge. The inner sum is therefore at
least $94-15\cdot9+5=-36$ if one neighbor has degree at least
three, and positive otherwise. At a vertex of degree one the
parenthesis is at least $-18$ unless its neighbor has degree six.
For maximum degree five we have $C\ge15$ by convexity on the
other six degrees. The right side is at least $86+R^2-18R>0$.
\item For maximum degree six the graph is a star with two extra
edges. Thus $C\ge19$ and at most three vertices have degree one,
each contributing at least $-28$ times its $\alpha_i$. The right
side is at least $126+R^2-18R-30>0$.
\end{enumerate}
Consequently $N\le7$. Combining this with $a+N\le31$ gives
\begin{equation}\label{eq:inc-local}
                       a+10N\le94 .
\end{equation}

\subsection{Counting the incidences}

An incidence consists of a copy of $D_4$ at this minimum and
one of its three internal frames. Each extra line in the full
frame is perpendicular to the four-space. Conversely, four
lines from one full frame recover this incidence uniquely. Their
half-sums and half-differences generate the entire intersection
of $L$ with their span by the rounding bound. Thus exactly
$\binom{k}{4}X_k$ incidences extend to size $k$.

Consider a $D_j$ on $j=6$ or $7$ frame axes, and all its
$\binom j4$ coordinate four-spaces. In either case let $a,N$
count the projected pairs of types four and five as above.
For each four-space, sum the two values of $r$ for its
noncoordinate frames. Count the same extra line again if it occurs
on a different four-space.
An extra line of one of these frames has representative $2y$,
where $y$ is a unit vector perpendicular to the four-space.
For a signed half-tuple $b$ on those axes with $2b$ in that
frame, $y+b$ is a shortest vector of $L$. Its projection $p$ off
the $D_j$ is nonzero since the $D_j$ is primitive and the four
half-integer entries preclude membership in $D_j$. It has type
four or five. Fix the sign of $p$ in each pair. A type-four pair
can account for at most one extra line, since the four tied
positions determine the four-space and the other horizontal
coordinates are fixed by rounding. These coordinates and $p$
determine $y$, since $y$ vanishes on the four chosen axes.
The class of $2y$ modulo $2L$ distinguishes the two internal
frames by primitivity of $D_4$. A type-five pair allows five
choices of four-space and two signs at the remaining tie. Each
choice fixes $y$ and therefore its frame.
Thus the sum over the four-spaces is at most $a+10N$.

For a full frame of size six the sum of $4-r'-r''$, with $r',r''$
the extension counts for the other two frames, is therefore at
least $4\cdot15-46=14$ by the assumed bound.
For a full frame of size $k\ge7$, apply \eqref{eq:inc-local}
to every choice of seven of its axes. We always use the full
extension counts in $L$, even if the $D_k$ on all the axes
is not primitive. Every choice of four occurs in exactly
$\binom{k-4}{3}$ of the seven-subsets, so the average of $4-r'-r''$ over its
$\binom{k}{4}$ incidences is at least $4-94/35=46/35$.
Summing over all full frames of size at least six and retaining
only positive contributions from the terms $2-r'$ and $2-r''$
gives
\[
             14X_6+\frac{46}{35}H\le 2(2X_4+5X_5),
\]
since a partner extending to size $k'$ contributes $6-k'$, positive
only for $k'=4,5$. There are $X_4$ and $5X_5$ such incidences,
respectively, and each occurs as a partner for at most the other
two internal frames of its own $D_4$.
This proves Proposition~\ref{prop:inc}.\qed

\section{Extensions over a frame of size six}\label{sec:inc6}

\begin{proposition}\label{prop:inc6}
Assume $L$ has rank twelve, squared minimum two, no copy of $E_7$
at this minimum, and $m\ge378$ shortest lines. Fix a full frame
$F$ of size six. Then $\mathcal E(F)\le46$, unless $m=378$
and $L$ has the unique form described in
Section~\ref{sec:unique}.
\end{proposition}

\subsection{The number of lifts in a projection class}

Take the $D_6$ generated by the pairwise half-sums and half-differences
of representatives of $F$. Write $P$ for the projection off this $D_6$, $G=P/2P$, and
$h_p=\|p\|^2$. Rounding gives horizontal squared distance at most
$1+6M^2-2M\le3/2$, where $M\le1/2$ is the largest distance to the
integers. Thus $D_6$ is primitive and the squared minimum of $P$
is greater than $1/2$, since equality requires six ties and gives
$E_7$. Also a shortest lift over $p\ne0$ cannot be odd-sum integral
horizontally. Such a lift could be written as $e_1+p$ by subtracting
a vector of $D_6$. Then $h_p=1$ and $2p=2(e_1+p)-2e_1$ would enlarge
the given frame, since $2p\equiv 2e_1\bmod 2L$.
Here it is essential that $F$ is the full frame of size six.
Hence a layer over $p\ne0$
has at most six shortest lifts unless it has four or five ties.
In detail, $s\ge1$ ties give $2^{s-1}$ choices, while without ties
one rounds uniquely or corrects parity on one of at most six
positions of maximal error.

The zero class in $G$ gives exactly the 30 shortest lines of
$D_6$, since nonzero vectors of $2P$ have squared length greater
than two. In the remaining classes we consider only nonzero
projected pairs admitting shortest lifts. Count lifts over one sign
of each pair. Write $a,N$ for the numbers of layers with
four and five ties, respectively, called ordinary and exceptional
in this section. As in the count over $D_7$, they account for at
most $a+10N$ extra lines. We will bound this quantity. In particular we need to rule
out $N=5$ and to understand equality when $N=6$.

\begin{lemma}\label{lem:multiplicity}
In a nonzero class of $G$ with at least two projected pairs admitting
shortest lifts, each pair contributes at most two lines and the
whole class contributes at most four lines.
\end{lemma}
\begin{proof}
Orient each such projected pair
in the class and label each shortest lift $l$ by the binary mask
of $d_l$ in
\[
           l=l_0+2w_l+d_l,\qquad w_l\in L,\quad d_l\in D_6,
\]
where $l_0$ is one fixed lift in the class. The mask records the odd entries and is
well-defined by primitivity. Within a layer these masks are
distinct. Two different nearest choices differ by one on at least
one coordinate, since we have excluded the odd integral coset.
Between different layers the masks
have distance four or six. Indeed the class of $l\pm l'$ modulo
$2L$ is represented by $d_l-d_{l'}$. Distance two would give a
horizontal root in this class. At distance zero it would be the
zero class or the given full frame. Both distances are impossible.
Neither signed sum is horizontal and one has squared length at most
four. A nonzero vector in $2L$ has squared length at least eight.
The class of $F$ has no shorter vector by the half-sum argument,
and all its lines of squared length four are horizontal by fullness. At distance four both sums are orthogonal to the
four differing positions, by the four horizontal lines of squared
length four in this class. Thus both lifts vanish on those positions.

A nonzero layer of multiplicity at least three has at least three nonzero
horizontal coordinates in each lift, by the rounding description.
Distance four to any other layer is therefore impossible.
Every mask of another layer would have to be complementary to
every one of its masks, impossible since the layer has two lifts
differing by a root. For a layer of multiplicity two, the two
lifts differ by a root and are nonzero on its two positions.
From either mask there is only one possible set of four differing
positions for a companion, and only one complement. Fixing one of
the two masks thus leaves at most two masks for all other layers
together. Hence there are at most four lines altogether. If all layers are singletons,
$k$ masks at mutual distances at least four satisfy
$4\binom{k}{2}\le6k^2/4$, giving $k\le4$.\qed
\end{proof}

\subsection{Signed half-sums}

We record how to correct a family of half-sums simultaneously.
For lifts $(x_j,p_j)\in L$ with $\sum_j p_j\in2P$, choose any
lift $(h,\sum_j p_j/2)$ and set $d_0=2h-\sum_j x_j\in D_6$.
Then for every choice of signs $s_j$,
\begin{equation}\label{eq:common}
 \frac12\left(d_0+\sum_j s_j x_j,\ \sum_j s_j p_j\right)\in L .
\end{equation}
Indeed, start with the chosen lift and subtract the terms whose
sign is negative. The same $d_0$ works throughout. We may now
reduce the horizontal part modulo $D_6$ separately for each choice.
If none of the projections vanishes, the mean squared length is
at least two. The projected contribution for independent uniform
signs is $\tfrac14\sum_j h_{p_j}$.

\begin{lemma}\label{lem:triple}
If three of the $a+N$ classes sum to zero, some choice of signs
makes the sum of their projections zero. All three are ordinary.
\end{lemma}
\begin{proof}
Apply~\eqref{eq:common} to one shortest lift per class.
If all eight projections were nonzero, reduce the corrected half-sums
horizontally. On four tied positions $I$ of the first lift, the
errors $u_i$ in rounding to integers are complemented to $1/2-u_i$
upon changing its sign. For any $j\in I$, with $M=\max_i u_i$,
the mean horizontal squared distance is at most
\[
 \mathbb E\left(1+\sum_{i\in I}u_i^2+2M^2-2M\right)
 \le\mathbb E\left(1+\sum_{i\in I}u_i^2+2u_j^2-2u_j\right)
 \le 5/4 ,
\]
since $2t^2-2t$ decreases on $[0,1/2]$, and
$\mathbb E u_i=1/4$, $\mathbb E u_i^2\le1/8$ on $I$.
The mean squared projected length is at most $3/4$.
Equality requires all three projections to have squared length one,
so each lift has four ties and two zeros. For each $j\in I$, equality forces $M=u_j$
pointwise by strict monotonicity and $u_j\in\{0,1/2\}$ by
$u_j^2\le u_j/2$. Both errors outside $I$ must also be $M$, since
their squared sum was bounded by $2M^2$. Changing the first sign complements just four errors,
a contradiction. Thus some signed sum of the projections vanishes. The corresponding
signed horizontal sum belongs to $D_6$ and is integral.
An exceptional layer would give at least thirteen ties in all,
forcing a position tied in all three lifts. The signed sum there
would be a half-integer.\qed
\end{proof}

If $N=1$, the set of these $a+N$ classes is disjoint from its
translate by the exceptional class by Lemma~\ref{lem:triple}.
Thus $a+N\le32$.
For $N=0$ we show $a\le40$. Suppose $a>40$. Every ordinary class
is in a triple by intersection with a translate in the group of
order $64$. In a triple every position is tied exactly twice, so
the third entry there is zero by integrality. Thus all these
projections are unit vectors. Their generated sublattice $W$ has
odd index in $P$, since more than $32$ classes span $G$.
Indeed $W/2W\to G$ is surjective, hence an isomorphism by rank.
All horizontal coordinates on $W$ are half-integral. Doubling
them and reducing modulo two gives a linear map
$W/2W\simeq G\longrightarrow\mathbb F_2^6$ recording the ties.
Every image word has weight zero, two or four since every class
is a sum of two ordinary classes and two masks of weight four
in length six differ in at most four positions.
All fibers have the same size. In image dimension $b\ge3$ at
most a fraction $5/8$ of the words have weight four. Indeed the
total weight is at most $3\cdot2^b$, and each nonzero word has
weight at least two, giving at most $2^{b-1}+1$ words of weight
four. In dimension at most two there are at most three nonzero
masks. For any fixed mask the horizontal lifts belong to at most
two cosets modulo $D_6$, according to sign parity. Within one coset
both signed sums of distinct unit projections lift with horizontal
part zero, so the projections are mutually orthogonal. This gives
at most $3\cdot2\cdot6=36$ layers. Both cases contradict $a>40$.

\subsection{Exceptional directions}

Assume henceforth $N\ge2$. The untied position of an exceptional
layer is different for each pair, by the argument for five ties
over $D_7$ using the common $D_5$. Write its horizontal part as a
signed half-tuple plus a correction of magnitude $d\in(0,1/2]$
in the untied position. Its projection $n$ has
$h_n=1/2+d-d^2$. The comparison of two signed half-tuples in
the $D_7$ argument applies verbatim on these six coordinates.
Explicitly, for two layers with half-tuples $s,t$ of the same
sign parity, subtract $s\pm t$ from the two signed sums.
The mean squared length is $1+d+d'$, forcing
$d=d'=1/2$ and allowing a parity switch. With opposite parities
the mean upper bound is $2-|d-d'|$. Thus all parameters agree
and the projections $n_i$ are orthogonal, indexed by their untied
positions. Write $\alpha=1/2-d$, so $h_{n_i}=3/4-\alpha^2$.
If $N\ge3$ then $\alpha=0$, since two sign parities must agree.

We will use
\begin{equation}\label{eq:inc6-dot}
          |\langle p,n_i\rangle|\le1/4
          \quad\text{for every ordinary projection }p.
\end{equation}
If position $i$ is tied in the ordinary lift, the three potentially
nonzero rounding errors of either signed sum are $1/2-t$ for
$t$ ranging over $\alpha$ and the two absolute untied entries of
the ordinary lift. Parity correction costs at most $2\min t$,
so the total squared lengths after reduction are at most
$5/2-\sum t+2\min t\pm2\langle p,n_i\rangle$, proving the bound.
Otherwise arrange the four common tied entries to agree, using
the remaining tie of the exceptional lift to adjust parity.
The two remaining coordinates are $(b,c)$ and $(z,1/2)$,
where $|z|=\alpha$, allowing a coordinate reflection.
The sum and difference on the four common axes have even
coordinate sum, so we may subtract them in $D_6$. The resulting
vectors have nonzero projections and their squared lengths
are $2\pm(2\langle p,n_i\rangle+2bz+c)$, so both equal two.
Comparison with roots in these two coordinates gives
$|b\pm z|+1/2\pm c\le1$. Hence $|2bz+c|\le1/2$, since
$2bz\le |b+z|$ and $-2bz\le |b-z|$. This proves
\eqref{eq:inc6-dot}.

\subsection{Separation of the ordinary classes}

No two ordinary classes differ by $n_i$ or by $n_i+n_j$ modulo
$2P$ for distinct exceptional directions. The first assertion
follows from the triple argument. For the second, suppose two
ordinary projections $p,q$ violate it. No signed sum of
$p,q,n_i,n_j$ vanishes by \eqref{eq:inc6-dot}, orthogonality and
$h_{n_i}>1/2$. Indeed, taking the inner product with $n_i$
would give $h_{n_i}\le1/4+1/4$. Use the fixed correction
in~\eqref{eq:common}.

Fix all signs except those of $n_i,n_j$. On each of the four
positions outside $i,j$ the rounding error is $1/4\pm x_l$,
$0\le x_l\le1/4$, with sign determined by the product of the
two free signs. In fact these two half-entries contribute
$(\pm s_i\pm s_j)/4$, either integral or half-integral, before
rounding. Write $X=\max_l x_l$. At $i$ the error has form
$1/4+s_j c_{s_i}$, where $s_i,s_j\in\{\pm1\}$ are the two signs.
Here $|c_+-c_-|\le\alpha$ by the Lipschitz bound for distance
to the integers upon flipping $s_i$. Conditional on $s_i s_j=\tau$,
the mean error at $i$ is $1/4+\tau(c_+-c_-)/2\ge1/4-\alpha/2$.
Using a position attaining $X$ for the product giving error
$1/4+X$, and position $i$ for the other product, gives
$\mathbb E M\ge1/4+X/2-\alpha/4$. Each of the two positions
$i,j$ has mean squared error at most $1/8$ by complementation.
Each outside position has mean squared error $1/16+x_l^2$.
Hence the mean squared horizontal distance is at most
\[
  1+4(1/16+X^2)+2/8-2\mathbb E M
      \le1+4X^2-X+\alpha/2\le1+\alpha/2 .
\]
The mean squared projected length over all signs is at most
$7/8-\alpha^2/2$. The sum is at most $2-(1/2-\alpha)^2/2<2$,
a contradiction.

For $N\ge3$ the same horizontal estimate is at most one for
any list in~\eqref{eq:common} containing two distinct exceptional
directions with independent uniform signs, since $\alpha=0$. In particular any subset of at
most five exceptional classes is independent. A relation with
at least two terms would give nonzero half-sums by orthogonality,
with projected squared length at most $5(3/4)/4=15/16$, impossible.
This argument gives no independence assertion for six terms. Independence for
$N=2$ follows from distinctness.

\subsection{Sums of three or four exceptional classes}

\begin{lemma}\label{lem:internal}
For $N\ge3$ a sum of three distinct exceptional classes gives no
shortest lifts. A sum of four distinct exceptional classes gives at
most four shortest lines.
\end{lemma}
\begin{proof}
Orient each $n_i$ so that its horizontal coset contains
$b_i=(\mathbf 1-e_i)/2$. Reversing all five tied signs interchanges
the two parities, and changing any even number is allowed modulo
$D_6$. Take a shortest lift $(z,w)$ in such a sum class of
size $k=3,4$. Keep $(z,w)$ fixed and apply~\eqref{eq:common}
with independent signs $s_i$ on the $k$ exceptional terms. This gives
\[
 \tfrac12\left(z+D,\ w+\sum_i s_i n_i\right),
 \qquad D\in d_0+\sum_i s_i b_i+2D_6
\]
for a fixed $d_0\in D_6$. All projections are nonzero since
$\|\sum_i s_i n_i\|^2=3k/4>2\ge\|w\|^2$. Minimize $\|D\|^2$
in its indicated coset, keeping $z$ out of this minimization.
We can impose $D(-s)=-D(s)$ because $2d_0\in2D_6$.
Thus $\mathbb E D=0$ and the mean squared length gives
\[
  8\le\mathbb E\big(\|z+D\|^2+\|w+\textstyle\sum_i s_i n_i\|^2\big)
       = 2+3k/4+\mathbb E\|D\|^2 .
\]
Reduce each entry modulo two to $0,\pm1/2,\pm1$. The sum modulo
four can be corrected by flipping a unit entry if present, or by
changing one half-entry to the opposite sign of magnitude $3/2$
at squared cost two.

For $k=3$ there are three half-entries. The other three positions
are units or zero according to the three pairwise sign products,
up to fixed offsets from $d_0$. Two pairwise products fix the
signs up to global reversal, so the chance of no unit is at most $1/4$,
and the mean cost is at most $3/4+3/2+2/4<6-9/4$, impossible.

For $k=4$ the four selected positions are half-entries and the
remaining two are units or zero according to the product of all
four signs. The mean is at most $1+1+2/2=3$, forcing equality.
In particular half the time both unit positions vanish and a
change at a half-entry is needed. For any one of these sign
patterns each of the four possible changes can be paired with
its negative for the opposite pattern, leaving the choices on
the other patterns fixed. In every case the mean squared length
is two and each vector has squared length at least two. Hence
all four choices give shortest vectors for this pattern.
Replacing an initial $D_j=\pm1/2$ by $-3D_j$ changes $\|z+D\|^2$
by $2-8D_jz_j$, so the four products $D_jz_j$ are equal.
Reducing $d_{0,j}+\frac12\sum_{i\ne j}s_i$ modulo two gives the
initial value $D_j=-(-1)^{d_{0,j}}(\prod_i s_i)s_j/2$.
Conditional on the given product, any two signs remain independent
and uniform. Equality of the products for every such pattern therefore
forces all four $z_j$ to vanish.
The remaining two coordinates give at most two nearest choices
unless the excluded odd integral coset occurs. Together with the
bound of Lemma~\ref{lem:multiplicity} this proves the assertion.\qed
\end{proof}

\subsection{Counting when there are at most five exceptional directions}

For $2\le N\le5$, ordinary classes in each coset of the span of
the exceptional classes form a binary code of length $N$ and
minimum distance at least three. Their maximum numbers for
$N=2,3,4,5$ are at most $1,2,2,4$, respectively. For the last two
bounds append a parity bit and sum the mutual distances, giving
$4\binom{k}{2}\le (N+1)k^2/4$ for $k$ words. In the span itself
there are no ordinary classes for $N\le4$. Singletons are exceptional,
pair sums have a shortest lift of multiplicity two when $\alpha=0$,
and sums of three and four were treated above. For $N=2$ a pair sum
cannot be ordinary by the triple argument. For $N=2,3,4$ this gives
$a\le15,14,6$, respectively, by multiplying the bound per coset
by $2^{6-N}-1$. Including $N=0,1$ we have
\[
\begin{array}{c|rrrrr}
 N&0&1&2&3&4\\ \hline
 \text{upper bound on }a&40&31&15&14&6\\
 \text{upper bound on }a+10N&40&41&35&44&46
\end{array}
\]

For $N=5$ the span contributes at most
\[
         30+5\cdot16+\binom52\cdot4+5\cdot4+8=178
\]
lines. Indeed over $n_i+n_j$ the horizontal coset has two ties
and otherwise integral entries, giving two shortest lifts, so
its class contributes at most four. The sum of all five classes
is distinct from each exceptional class by independence, so it
contributes at most eight lines. In the other coset at most four classes
are ordinary and all remaining classes give at most six lines,
so $m\le178+4\cdot8+28\cdot6=378$.

Equality would require four ordinary classes in the other coset
and six shortest lines in each of its 28 remaining classes.
For any ordinary class there, with projection $p$, its translate by
$n_i$ is not ordinary. The six shortest lines of this translate
must lie in a single layer, say over $q$. Six nearest choices
require a parity correction with all six rounding errors equal
to some $R\in(0,1/2)$. In particular every horizontal entry is
nonintegral and $h_q=1+2R-6R^2\le7/6$. Use the three-class
averaging argument with $n_i,p,q$, taking $n_i$ first. The mean
horizontal squared distance is at most $5/4$ and the mean projected
squared length at most $(3/4+1+7/6)/4=35/48$. Their sum is
at most $95/48<2$.
A signed sum of the projections must therefore vanish.
At a common tied position of the lifts of $n_i$ and $p$ this
forces the corresponding entry over $q$ to be integral, a
contradiction. Thus $N=5$ is impossible.

\subsection{Six exceptional directions and uniqueness}\label{sec:unique}

Suppose $N=6$ and let $U=\sum_i\mathbb Z n_i$. The quotient $P/U$
has no element of odd prime order $\ell$. Reducing its $\ell-1$
nonzero multiples to coefficients in $[-1/2,1/2]$ in the orthogonal
basis gives mean squared coefficient at most
$(\ell+1)/(12\ell)\le1/9$ per position by summing squares.
This contradicts the squared minimum greater than $1/2$ since
$6(3/4)/9=1/2$. The only possible order-two element is the half-sum
of all six directions by independence of any five. An element of
order four would then reduce to six signed quarters, again too
short. Since $U$ has full rank, these restrictions imply $[P:U]\le2$.
Indeed $P/U$ is a finite abelian $2$-group by the odd-prime
exclusion. Without an element of order four, every nonzero
element has order two, and there is at most one such element.
The possible extra coset consists of half-integer coefficients. Its projections of squared length at most
two have all coefficients $\pm1/2$ and squared length $9/8$, so
each has at most six shortest lifts since four ties already
require squared height at most one. Inside $U$ only singletons
and signed pair sums can contribute outside $D_6$. We obtain
\[
       m\le30+6\cdot16+4\binom62+32\cdot6=378 .
\]
If $m=378$, the extra coset must occur. Thus all six exceptional
classes sum to zero in $P/2P$, even though any five are independent.
Use the orientation of Lemma~\ref{lem:internal}, with
$b_i=(\mathbf 1-e_i)/2$. Reversing a direction only changes the
half-sum by an element of $U$. For a lift of
$q=\tfrac12\sum_i n_i$ write its horizontal part as
\[
             x=\tfrac54\mathbf 1+\tfrac12 z,\qquad z\in D_6 ,
\]
since twice the lift differs from the sum of the six chosen lifts
by a horizontal lattice vector. All six rounding errors of $x$
are $1/4$. The nearest integer tuple must have odd sum, since
$9/8+6/16<2$. The same holds for $x-b_j$ over $q-n_j$ for every
$j$. Subtracting $b_j$ decreases the nearest integer by one exactly
at the odd positions of $z$ outside $j$. Their number is therefore
even. Since $z\in D_6$, every $z_j$ is even. The odd-sum condition
now determines $x$ modulo $D_6$ as $e_1+\tfrac14\mathbf 1$.

Consequently $L$ is generated by the horizontal $D_6$, the six
$(b_i,n_i)$, and $(e_1+\tfrac14\mathbf 1,q)$. These lifts generate
all projections and the kernel is exactly $D_6$. The directions
$n_i$ are orthogonal with squared length $3/4$, so the description
determines a single isometry class. This proves
Proposition~\ref{prop:inc6}.\qed

\subsection{Proof of Theorem~\ref{th:main}}

If $m\ge378$, Section~\ref{sec:e78} excludes $E_7$.
Inequality~\eqref{eq:key} and Proposition~\ref{prop:inc} force a
full frame of size six with more than 46 extra lines across the
other frames on its coordinate four-spaces. By
Proposition~\ref{prop:inc6}, $m=378$ and there is at most one
isometry class at squared minimum two. Since $K_{12}$ attains
this count, it is the unique maximizer up to similarity.
This proves Theorem~\ref{th:main}.\qed

\paragraph{Verification.}
All polynomial tests in Section~\ref{sec:angle} are rational.
The auxiliary script \texttt{anc/geometry.py} also checks the
trace estimate for every graph on seven vertices with eight edges,
the two signed averages in Lemma~\ref{lem:internal}, and the
$64$ possible horizontal classes over $q$. These are additional
checks on the preceding arguments.

\end{document}